\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsthm}

\newtheorem{theorem}{Theorem}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\PU}{PU}
\newcommand{\T}{\mathbb T}
\title{Reconstructing purely infinite simple \(C^*\)-algebras\\ from abstract automorphism groups}
\author{requirebuzz}
\date{17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
An abstract automorphism group determines its separable unital purely infinite simple \(C^*\)-algebra up to isomorphism or anti-isomorphism. The same is true of either of the projective unitary groups, with or without restriction to the identity component. We extract unquotiented unitary groups of corners from derived centralizers of elements of order three. The extraction is algebraic and needs no nuclearity, UCT, or \(K_1\) hypothesis. Every abstract isomorphism of the automorphism groups in the separable case is automatically a homeomorphism for the point-norm topology.
\end{abstract}

\section{Statement and inputs}
Write \(U(A)\) for the norm unitary group, \(U_0(A)\) for its identity component, \(\PU(A)=U(A)/\T\), and \(G(A)=U_0(A)/\T\), where the circle consists of scalar multiples of the unit. The group \(\Aut(A)\) consists of complex-linear \(*\)-automorphisms.

\begin{theorem}\label{thm:main}
Let \(A,B\) be unital purely infinite simple \(C^*\)-algebras.
\begin{enumerate}
\item \(G(A)\), identified with \(\Ad(U_0(A))\), is the least nontrivial normal subgroup of \(\Aut(A)\), and is the derived subgroup of \(\PU(A)\).
\item From \(G(A)\) one recovers the ordered set of projections, orthogonality, complementation, the conjugation action of \(G(A)\), and the group \(K_0(A)\) with its specified unit. One also recovers \(U_0(pAp)\) as an abstract group for every nonzero proper projection \(p\).
\item If \(A,B\) are separable, the abstract group isomorphisms \(\Aut(A)\cong\Aut(B)\), \(G(A)\cong G(B)\), and \(\PU(A)\cong\PU(B)\) are each equivalent to \(A\cong B\) or \(A\cong B^{\mathrm{op}}\) as \(*\)-algebras. If both are UCT Kirchberg algebras, this is equivalent to \(A\cong B\).
\item For separable \(A,B\), every abstract isomorphism between their automorphism groups, or between their groups \(G\), is a homeomorphism for the point-norm or quotient-norm topology, respectively.
\end{enumerate}
\end{theorem}

We use the standard purely infinite simple projection and unitary facts in Aiello \cite[Proposition 2.1(d)--(e), Lemma 5.1]{aiello}: nonzero projections representing the same \(K_0\) class are Murray--von Neumann equivalent; \(U/U_0\cong K_1\); and a decomposition of the unit class into finitely many classes is realizable by a partition of the unit into nonzero orthogonal projections. A nonzero corner is itself unital purely infinite simple and its inclusion induces the usual full-corner \(K\)-theory isomorphisms. We use Chand--Robert \cite[Theorems A, B and 5.3, Corollary 6.5]{cr}: \(U_0\) is perfect and its scalar quotient is nonabelian simple in the purely infinite simple case; for separable such algebras \(U_0\) has invariant automatic continuity; finally, an abstract isomorphism of the unquotiented \(U_0\)'s of separable prime unital traceless \(C^*\)-algebras with full square-zero elements recovers the algebra up to \(*\)-anti-isomorphism.

\section{Recognizing the projective group}
The center of \(A\) is the scalar algebra, so \(G(A)=\Ad(U_0(A))\) under the natural identification. It is normal in \(\Aut(A)\). Its centralizer there is trivial: if \(\alpha\) centralizes it, then for each \(h=h^*\),
\[
\alpha(e^{ith})=\lambda(t)e^{ith}\qquad(t\in\mathbb R).
\]
The scalar is a continuous character, hence \(e^{ict}\) for some real \(c\). Differentiation at zero gives \(\alpha(h)=h+c1\). Equality of spectra forces \(c=0\). The self-adjoint elements span \(A\), so \(\alpha=1\). If a normal subgroup \(N\) has trivial intersection with \(G(A)\), then \([N,G(A)]\) lies in that intersection, forcing \(N=1\). Otherwise simplicity forces \(G(A)\le N\). Finally \(U/U_0\) is abelian and \(U_0\) is perfect, so \(\PU(A)'=G(A)\).

\section{Derived centralizers and corners}
Let \(\pi:U_0(A)\to G(A)\) be the quotient, let \(g\in G(A)\) have order three, and let \(D_g=C_{G(A)}(g)'\). A scalar correction makes a lift \(v\) satisfy \(v^3=1\); thus \(v=\sum_i\zeta^i p_i\), where \(\zeta=e^{2\pi i/3}\) and the nonzero \(p_i\)'s form a partition of the unit with \(r=2\) or \(3\) parts. For a lift \(w\) of an element of the centralizer, \(wvw^*=\lambda v\), with \(\lambda^3=1\). The resulting character on the centralizer is trivial on the derived subgroup, so lifts of \(D_g\) are block diagonal.

For each nonzero \(p_i\), the subgroup consisting of images of \(u+1-p_i\) for \(u\in U_0(p_iAp_i)\) lies in \(D_g\): it lies in the centralizer and is perfect. This proves that
\[
 Z(D_g)=\T^r/\T.
\]
Indeed block scalars are in \(D_g\) by the preceding inclusion, and commute with every element in it. Conversely, for a lift of an element central in \(D_g\), conjugation commutes projectively with each corner one-parameter unitary group. The spectrum-shift argument applied to its self-adjoint generator in \(A\) makes this actual commutation, so each block is a scalar. It follows that \(r=2\) is recognized by \(|Z(D_g)[2]|=2\); the value is \(4\) when \(r=3\).

In the two-block case no nontrivial rotation of the three roots preserves the two-point spectral support. Hence every lift of the centralizer is block diagonal. Since each block quotient \(U/U_0\) is abelian, any commutator of such lifts has both blocks in their identity components. Together with the reverse inclusion by perfection this gives
\[
 D_g=\pi\big(U_0(pAp)\times U_0((1-p)A(1-p))\big).
\]
The quotient by its center is the product of the two nonabelian simple projective corner groups. The two embedded factors are recoverable as the minimal nontrivial normal subgroups: a normal subgroup with a nontrivial projection to a factor has nontrivial intersection with that factor by taking a commutator, and then contains the factor by simplicity. The full inverse images of these factors in \(D_g\) are \(H_p\) and \(H_{1-p}\), where
\[
 H_p=\{\pi(u+1-p):u\in U_0(pAp)\}.
\]
In fact the other block of an inverse image is scalar and can be removed by one global scalar. The displayed map is injective since the complementary block is nonzero. Every nonzero proper projection supplies one of these subgroups: use \(v=\zeta p+1-p\), joined to the unit by a one-parameter path.

\section{Projection geometry and \(K\)-theory}
For nonzero proper projections \(p,q\), the subgroups \(H_p,H_q\) commute elementwise precisely when \(pq=0\). Orthogonality implies commutation directly. Conversely, apply projective commutation to the embedded one-parameter groups and use the spectrum-shift argument. This implies \(pAp\) and \(qAq\) commute elementwise, so \(p,q\) commute. If \(pq\ne0\), the corner \(pqA pq\) is a noncommutative subset of both corners, a contradiction. If \(H_p=H_q\), commutation with the recovered complementary subgroups gives both \(p\le q\) and \(q\le p\). Thus the recovered subgroups are exactly the nonzero proper projections without repetitions. Complementation pairs the two factors of each two-block centralizer. Adjoin the zero and unit projections, order by orthogonality to the complement, and use the join for the sum of orthogonal projections. Conjugation of the recovered subgroups gives exactly conjugation of projections.

Two nonzero proper projections are \(G(A)\)-conjugate exactly when their \(K_0\) classes agree. Necessity follows from unitary equivalence. For sufficiency their complements also have equal classes, so the two pairs of partial isometries add to a unitary \(w\) carrying \(p\) to \(q\). The full corner \(pAp\) realizes all \(K_1(A)\) classes by block unitaries. Multiplication of \(w\) on the right by one such block unitary of inverse class fixes the image of \(p\) and puts the product in \(U_0(A)\).

Each class in \(K_0(A)\) occurs as a nonzero proper projection, using a two-part decomposition of the unit class. For any two classes, a three-part decomposition realizes them by orthogonal nonzero projections with nonzero complement. Their sum is proper, and its orbit is the sum of the two classes, independently of the chosen representatives. Thus this operation reconstructs the group. The class of the unit is the sum of the orbit classes of any proper nonzero projection and its complement.

\section{Reconstruction and topology}
Choose a proper nonzero \(p\) with the unit class, and let \(q\) be the corresponding projection under an isomorphism of the groups \(G\). Then \(pAp\cong A\) and \(qBq\cong B\) by the equivalence of each projection to the unit. The extracted groups \(H_p,H_q\) therefore give an abstract isomorphism \(U_0(A)\cong U_0(B)\). In the separable case Chand--Robert's criterion applies: simplicity implies primeness, pure infiniteness excludes tracial states, and two orthogonal nonzero equivalent projections give a nonzero square-zero partial isometry, necessarily full. The converse implications follow by transporting automorphisms and unitaries using an isomorphism, or composing the transport by an anti-isomorphism with \(u\mapsto u^*\) on unitary groups. The opposite algebra of a UCT Kirchberg algebra has the same graded \(K\)-theory and unit class, so the UCT classification \cite{phillips} removes the opposite-algebra ambiguity there.

For continuity, the quotient norm distance on \(G(B)\) is bi-invariant and separable. Apply invariant automatic continuity to the composition \(U_0(A)\to G(A)\to G(B)\), and pass to the quotient. Applying the same argument to the inverse makes the isomorphism a homeomorphism. The point-norm topology of \(\Aut(A)\) is the topology of pointwise convergence of its conjugation action on \(G(A)\). One inclusion follows from norm continuity. For the converse, let \(\alpha_i,\alpha\) be a net with conjugation action convergent pointwise. For each \(h=h^*\), choose \(t>0\) sufficiently small that \(u=e^{ith}\) has spectrum in an arc of length less than \(\pi\). There are phases with \(\lambda_i\alpha_i(u)\to\alpha(u)\) in norm. Any subnet limit \(\lambda\) preserves \(\sigma(u)\) by spectral continuity for normal elements. No nonidentity rotation preserves a nonempty subset of such an arc, since its orbits are regular polygons or dense. Compactness of the circle gives \(\lambda_i\to1\); continuous functional calculus with an argument on the fixed arc gives \(\alpha_i(h)\to\alpha(h)\). The self-adjoint spanning property gives point-norm convergence. An abstract isomorphism of automorphism groups intertwines the conjugation actions on their characteristic groups \(G\), and is thus bicontinuous.

\section{Matrix-amplified Cuntz algebras and scope}
For finite \(n\ge2\), the unit in \(K_0(M_a(\mathcal O_n))\) is \(a\in\mathbb Z/(n-1)\), and \(K_1=0\). Two residues in \(\mathbb Z/N\) lie in the same automorphism orbit precisely if they have the same gcd with \(N\): after cancelling the gcd, lift the unit modulo the smaller modulus to a unit modulo \(N\) by avoiding the extra prime divisors. For \(\mathcal O_\infty\) the pointed group is \((\mathbb Z,a)\), so positive matrix sizes themselves must match. Consequently the automorphism groups of finite amplifications are isomorphic exactly when \(n=m\) and \(\gcd(a,n-1)=\gcd(b,n-1)\); in the two infinite-index cases exactly when \(a=b\); and never across a finite and infinite index. Pointed \(K_0\) alone does not suffice to determine the groups in general because UCT Kirchberg examples with identical pointed \(K_0\) and distinct \(K_1\) exist \cite{phillips}.

Aiello already distinguishes \(\mathcal O_n\) by the number of conjugacy classes of order dividing three and identifies the inner group when \(K_1=0\) \cite[Theorem A, Remark 5.4]{aiello}. Earlier reconstruction from the full unquotiented unitary group \cite{arbg}, and from \(U_0\) \cite{cr}, starts with a different input. The added step here is recovering actual unquotiented corner groups from abstract projective or automorphism groups. For nonseparable algebras only the algebraic assertions of parts 1--2 are claimed.

\noindent AI tools used: ChatGPT

\begin{thebibliography}{9}
\bibitem{aiello} V. Aiello, \emph{The abstract automorphism group of the Cuntz algebra \(\mathcal O_n\) remembers \(n\)}, arXiv:2612.00200, 2026.
\bibitem{arbg} A. Al-Rawashdeh, A. Booth and T. Giordano, \emph{Unitary groups as a complete invariant}, J. Funct. Anal. 262 (2012), 4711--4730.
\bibitem{cr} A. Chand and L. Robert, \emph{Simplicity, bounded normal generation, and automatic continuity of groups of unitaries}, Adv. Math. 415 (2023), 108894.
\bibitem{phillips} N. C. Phillips, \emph{A classification theorem for nuclear purely infinite simple \(C^*\)-algebras}, Doc. Math. 5 (2000), 49--114.
\end{thebibliography}
\end{document}